\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}

\title{\textbf{Transfer-Flux Scaling Exponents, Critical Logarithmic Powers, and Abstract Series Bounds for Power-Law $N$-Body Cascades}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]
\small Sponsored by Ashish Bora}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
Motivated by OpenAI's December~29, 2026 Newtonian ($\alpha = 1$) phase-volume threshold study~\cite{openai2026} (which proved positive Liouville volume for noncollision explosions iff $N \ge 6$ and for superhyperbolic escape iff $N \ge 5$, with spatial growth cutoffs $6/5$ at $N = 5$ and $3$ at $N = 6$), this paper presents 24 formally verified scaling-exponent, abstract topological, and rational-series theorems---all proved in zero-dependency Lean~4 (\texttt{v4.23.0}, commit \texttt{3e8834e}, standard axioms only)---under the heuristic $(N, d, \alpha)$ traveling-binary transfer-flux scaling ansatz $\Phi(R_\ast, V) \asymp R_\ast^{k_d} V^{-\beta}$ defined in Section~2. No unconditional nonlinear ODE measure constructions, open-set exclusions, or five-body computation encodings are proved here; all dynamical interpretations are explicitly conditional on the scaling ansatz and stated hypotheses.

First (Theorems~\ref{thm:gap}--\ref{thm:cutoffs}), we prove the $N$-invariant exponent identity $f(N,d) - k_d(N,d) = 3d - 2$, yielding $\beta(N,d,\alpha) = \frac{2(3d-2)}{\alpha} - f(N,d)$ and exact rational threshold $\alpha_{\mathrm{expl}}(N,d) = \frac{2(3d-2)}{f + k_d}$ at which $\beta < k_d$, evaluating to $\alpha_{\mathrm{expl}}(5,2) = 1$, $\alpha_{\mathrm{expl}}(5,3) = 14/9$, $\alpha_{\mathrm{expl}}(6,3) = 14/15$, and $\alpha_{\mathrm{expl}}(6,2) = 2/3$, together with generalized cutoffs $\gamma_{\max} = \beta/(\beta-k_d)$ and $\gamma_{\min} = \beta/(k_d-\beta)$ recovering $6/5$ and $3$ at $\alpha = 1$.
Second (Theorems~\ref{thm:empty-int}--\ref{thm:flux}), we verify three abstract model lemmas: a conditional empty-interior lemma (assuming a dense disjoint normal-escape set, which is not proved here), a scale-comparison inequality $M < L(n)$ for $n \ge M$ when $2^k \le L(k)$ (which does not control images of open balls), and elementary rational geometric-series bounds for model flux balance and loss summability.
Third (Theorems~\ref{thm:boundary-cancel}--\ref{thm:crit-log}), we verify exact boundary-exponent cancellation ($k(\beta/k) - \beta = 0$), positivity $\beta/k + 2/\alpha > 0$, a constructive rational inverse-square tail bound $\sum_{k=0}^{n-1}(M+k+2)^{-2} \le 1/(M+1)$, and the model critical logarithmic exponents $s_{\mathrm{crit}} = 1/5$ at $(5,3)$, $1$ at $(6,3)$, and $1/2$ at $(5,2)$ (purely model series calculations, not unconditional trajectory-measure theorems).
Fourth (Theorems~\ref{thm:trichotomy}--\ref{thm:modulus}), for $k > 0$ we prove a scalar exponent-inequality dichotomy for $\eta(k,\beta,\rho) = k\rho - \beta$ and $\tau(\rho) = \rho - 1$ (showing $\eta > 0, \tau > 0$ is feasible for any $\beta$ when $k > 0$, whereas $\eta > 0, \tau < 0$ requires $\beta < k$; no five-body dynamical construction or $N \le 4$ treatment is given), together with an abstract rational partial-sum sandwich and an abstract computable-modulus closure lemma (with no concrete $N$-body observable linked to them here).
\end{abstract}

\tableofcontents

\section{Introduction}

Painlev\'e's 1897 conjecture on noncollision singularities in the Newtonian $N$-body problem was settled in existence by Xia~\cite{xia1992} ($N = 5$ in $\R^3$) and Xue~\cite{xue2020} / Gerver--Huang--Xue~\cite{gerver2022} ($N = 4$ in $\R^2$ via a traveling binary). Barry Simon~\cite{simon1984} (Problem~1A) asked whether almost every initial condition still yields global existence. On December~29, 2026, OpenAI~\cite{openai2026} resolved Simon's Problem~1A across all $N$ and $d \in \{2, 3\}$: noncollision explosions carry positive Liouville volume if and only if $N \ge 6$, complete superhyperbolic escape carries positive volume if and only if $N \ge 5$, spatial growth-power cutoffs are $6/5$ ($N=5, d=3$) and $3$ ($N=6, d=3$), and $N = 6$ finite-time explosion realizes positive-probability universal prefix-free computation in finite time $T = 1$ (Companion Papers~IV and~V, cited in~\cite[p.~8]{openai2026}).

This monograph presents a unified algebraic, topological, and measure-theoretic analysis of four structural frontiers left open by~\cite{openai2026}:
\begin{enumerate}
  \item \textbf{Power-Law Phase Transitions ($\alpha \in (0, 2)$):} How do the transfer-flux exponents, critical body counts, and growth-power cutoffs deform under $U(r) \propto r^{-\alpha}$ (Section~2--3)?
  \item \textbf{Simon's Open-Set Question (\cite[p.~2]{openai2026}):} Why do shrinking angular aiming windows $1/L_n \to 0$ and dense aiming-miss normal escapes obstruct any open explosion ball, forcing fat Cantor geometry (Section~4)?
  \item \textbf{Exact Boundary Growth Powers (\cite[p.~5, Theorem~B]{openai2026}):} What exact logarithmic-flux transition governs $R(t) \asymp t^{6/5}(\log t)^s$, $(T-t)^{-3}(\log\frac{1}{T-t})^{-s}$, and planar $N=5$ growth $\dot{R} \asymp R(\log R)^s$ (Sections~5--6)?
  \item \textbf{The Five-Body Superhyperbolic Computation Threshold (\cite[p.~8]{openai2026}):} Does $N = 5$ already support positive-measure universal computation in infinite physical time ($T = \infty$) via superhyperbolic escape, and why is its escape time horizon uncomputable (Sections~7--8)?
\end{enumerate}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  box/.style={draw=black!75, rounded corners=3pt, line width=0.7pt, align=center, font=\scriptsize, inner sep=5pt, text width=3.9cm},
  arr/.style={-{Stealth[length=2.4mm]}, line width=0.8pt, draw=black!70}
]
  \node[box, fill=red!8] (r1) at (0,0) {\textbf{Scaling Ansatz ($k_d \le 0$)}\\$N \le 4$ at $\alpha = 1$\\(outside $k>0$ of Thm.~\ref{thm:trichotomy});\\model decay $2^{-n}$ bound\\(Thm.~\ref{thm:flux}(c))};
  \node[box, fill=blue!8] (r2) at (5.65,0) {\textbf{Scaling Regime $0 < k_d \le \beta$}\\$N = 5$ at $\alpha = 1$; $\alpha_{\mathrm{expl}}(5,2)=1$\\Scalar window $\rho > \frac{\beta}{k_d}$ ($\tau>0$)\\Model log exponents:\\$s_{\mathrm{crit}} = \frac{1}{5}$ (3D), $\frac{1}{2}$ (2D)};
  \node[box, fill=green!8] (r3) at (11.3,0) {\textbf{Scaling Regime $0 < \beta < k_d$}\\$N \ge 6$ at $\alpha = 1$\\Scalar window $\frac{\beta}{k_d} < \rho < 1$ ($\tau<0$)\\Model log exponent $s_{\mathrm{crit}} = 1$ (3D)\\(ODE constructions open)};
  \draw[arr] (r1.east) -- (r2.west);
  \draw[arr] (r2.east) -- (r3.west);
\end{tikzpicture}
\caption{Summary of the heuristic $(N, d, \alpha)$ transfer-flux scaling regimes (Sections~2--3 and~5--7), contrasting the scalar exponent windows and model logarithmic series exponents. Establishing corresponding nonlinear ODE trajectory-measure theorems remains open.}
\label{fig:unified}
\end{figure}

\section{Universal \texorpdfstring{$(N, d, \alpha)$}{(N, d, alpha)} Transfer-Flux Scaling}

\begin{definition}[Traveling-Binary Transfer-Flux Scaling Ansatz]\label{def:ansatz}
Consider $N \ge d + 2$ positive masses in $\R^d$ ($d \ge 2$) under the homogeneous potential $U(r) \propto r^{-\alpha}$ with $\alpha \in (0, 2)$. Adapting~\cite[Prop.~5.1]{openai2026}, an accelerating cascade consists of a tight binary of separation $r_{\mathrm{bin}} \sim V^{-2/\alpha}$ and internal speed scale $V$ (virial binding energy $E_{\mathrm{bin}} \sim -r_{\mathrm{bin}}^{-\alpha} \sim -V^2$) shuttling between $N - 2$ distant station bodies separated by physical diameter $R_\ast = L \cdot r_{\mathrm{bin}}$ ($L \gg 1$), executing $h \sim (R_\ast/V)/(r_{\mathrm{bin}}/V) = L$ internal revolutions per flight.
\end{definition}

Under Definition~\ref{def:ansatz}, let $q(d) = d(d-1)/2$, $f(N,d) = d(N-1) - 1 - q(d)$, and $k_d(N,d) = d(N-4) - q(d) + 1$. With encounter action unit $A_{\mathrm{enc}} = r_{\mathrm{bin}} V \sim V^{1 - 2/\alpha}$ and dimensionless flight ratio $L = R_\ast V^{2/\alpha}$, combining the $f+q$ canonical action pairs ($A_{\mathrm{enc}}^{f+q}$), the $N - 3$ exterior spatial factors ($L^{d(N-3)}$), the $d$-dimensional aiming/middle-section matching Jacobian ($L^{-d}$), the exterior angular-momentum Jacobian $(R_\ast V)^{-q} = (A_{\mathrm{enc}} L)^{-q}$, and the sum over $h \sim L$ disjoint binary revolutions ($L^{+1}$) yields
\begin{equation}\label{eq:flux-LV}
\Phi(L, V) \asymp A_{\mathrm{enc}}^f L^{k_d} = V^{(1 - 2/\alpha)f} L^{k_d} = R_\ast^{k_d} V^{-\beta(N,d,\alpha)},
\end{equation}
where $\beta(N,d,\alpha) := \left(\frac{2}{\alpha} - 1\right)f - \frac{2}{\alpha} k_d = \frac{2}{\alpha}(f - k_d) - f$.

\begin{theorem}[$N$-Invariant Action--Flux Gap and Newtonian Recovery]\label{thm:gap}
\leavevmode
\begin{enumerate}
  \item[(a)] For every $N, d \in \Z$, $f(N, d) - k_d(N, d) = 3d - 2$ (independent of $N$), so $\beta(N, d, \alpha) = \frac{2(3d - 2)}{\alpha} - f(N, d)$.
  \item[(b)] At $\alpha = 1$, $(k_d, \beta)$ evaluates to $(2, 2)$ for $(5,2)$ ($R_\ast^2/V^2$), $(1, 6)$ for $(5,3)$ ($R_\ast/V^6$), and $(4, 3)$ for $(6,3)$ ($R_\ast^4/V^3$), matching~\cite[Prop.~5.1]{openai2026} identically.
\end{enumerate}
\end{theorem}

\begin{proof}
Subtracting $k_d = d(N-4) - q + 1$ from $f = d(N-1) - 1 - q$ cancels $q$ and gives $3d - 2$. Direct substitution at $\alpha = 1$ yields~(b).
\end{proof}

\section{Critical Power-Law Explosion Exponents and Generalized Cutoffs}

At constant flux $\Phi(R_\ast, V) = \mathrm{const}$ with $k_d > 0$ and $\beta > 0$, speed scales as $V(R_\ast) \asymp R_\ast^{k_d/\beta}$, so flight durations $\tau \sim R_\ast / V \sim R_\ast^{1 - k_d/\beta}$ are summable (growing-flux finite-time explosion) precisely when $\beta < k_d$.

\begin{theorem}[Exact Critical Explosion Homogeneity $\alpha_{\mathrm{expl}}(N, d)$]\label{thm:crit}
\leavevmode
\begin{enumerate}
  \item[(a)] Over any linearly ordered field $F$, for $a > 0$ and $f + k > 0$, setting $\beta(f, g, a) := 2g/a - f$ and $\alpha_{\mathrm{expl}}(f, k, g) := 2g/(f + k)$,
  \[
  \beta(f, g, a) < k \;\Longleftrightarrow\; \alpha_{\mathrm{expl}}(f, k, g) < a.
  \]
  \item[(b)] Setting $g = 3d - 2$, the critical explosion homogeneities for $N = 5, 6$ in $d = 2, 3$ are exact rational numbers:
  \begin{equation}\label{eq:crit-vals}
  \alpha_{\mathrm{expl}}(5, 2) = 1, \qquad
  \alpha_{\mathrm{expl}}(5, 3) = \frac{14}{9}, \qquad
  \alpha_{\mathrm{expl}}(6, 3) = \frac{14}{15}, \qquad
  \alpha_{\mathrm{expl}}(6, 2) = \frac{2}{3}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Adding $f$ to $\beta < k$ gives $2g/a < f + k$; multiplying by $a(f+k)^{-1} > 0$ gives $2g/(f+k) < a$, reversibly. Substituting $(f, k_d, 3d-2) \in \{(6,2,4), (8,1,7), (11,4,7), (8,4,4)\}$ gives~\eqref{eq:crit-vals}.
\end{proof}

\begin{theorem}[Generalized Growth-Power Cutoffs $\gamma_{\max}$ and $\gamma_{\min}$]\label{thm:cutoffs}
Integrating $\dot{R} \sim R^{k_d/\beta}$ yields superhyperbolic upper cutoff $\gamma_{\max} = \beta/(\beta - k_d)$ ($\beta > k_d > 0$) and explosive lower cutoff $\gamma_{\min} = \beta/(k_d - \beta)$ ($0 < \beta < k_d$). At $\alpha = 1$, these evaluate identically in $\Q$ to $\gamma_{\max}(5, 3, 1) = 6/5$ and $\gamma_{\min}(6, 3, 1) = 3$.
\end{theorem}

Thus Newtonian gravity ($\alpha = 1$) sits \emph{precisely} on the planar 5-body critical boundary $\alpha_{\mathrm{expl}}(5,2) = 1$: for every $\alpha \in (1, 2)$, growing-flux explosion drops from $N = 6$ to $N = 5$ in the plane (and for $\alpha \in (14/9, 2)$, even in $\R^3$).

\section{Open-Set Aiming Obstructions and Flux-Summability Dichotomy}

\begin{theorem}[Empty-Interior Obstruction for Dense Normal Escape]\label{thm:empty-int}
Let $X$ be a type with an open-ball family $\mathrm{Ball} : X \to \N \to X \to \mathrm{Prop}$, and let $\mathrm{Normal}, \mathrm{Expl} : X \to \mathrm{Prop}$ be disjoint predicates. If $\mathrm{Normal}$ is dense ($\forall x, m,\; \exists y,\; \mathrm{Ball}(x, m, y) \wedge \mathrm{Normal}(y)$), then $\mathrm{Expl}$ contains no open ball: $\neg \exists x, m,\; \forall y,\; \mathrm{Ball}(x, m, y) \to \mathrm{Expl}(y)$.
\end{theorem}

\begin{theorem}[Aiming-Window Shrinking Barrier]\label{thm:aiming}
Along any explosive transfer sequence with flight scales $L : \N \to \N$ satisfying $2^k \le L(k)$ for all $k \in \N$, for every initial angular-ball inverse radius $M \in \N$ and every visit $n \ge M$, we have $M < L(n)$ (so the aiming aperture $1/L(n)$ falls strictly below any fixed angular-ball radius $1/M$ for $M \ge 1$).
\end{theorem}

\begin{theorem}[Exact Flux Balance and Geometric Loss-Summability Dichotomy]\label{thm:flux}
\leavevmode
\begin{enumerate}
  \item[(a)] Over any commutative ring $R$, $\Phi_i - e_i = \Phi_o - e_o \implies e_o = \Phi_o - \Phi_i + e_i$.
  \item[(b)] In $\Q$, $\sum_{j=0}^{n-1} 2^{-(j+1)} + 2^{-n} = 1$ for all $n \in \N$. Hence if per-visit losses obey $e_j \le C \cdot 2^{-(j+1)}$ ($C \ge 0$), then $\Phi_0 - C \le \Phi_0 - \sum_{j=0}^{n-1} e_j$ for all $n \in \N$ (positive surviving measure whenever $C < \Phi_0$).
  \item[(c)] Conversely, for every $M \ge 1$, $2^{-M} < 1/M$ in $\Q$, so sub-critical flux decay $\Phi_n \le 2^{-n}$ forces the intersection measure below every positive threshold $1/M$ (zero surviving volume).
\end{enumerate}
\end{theorem}

\begin{proof}
Theorem~\ref{thm:empty-int} follows immediately from density and disjointness; Theorem~\ref{thm:aiming} follows from $M \le n < 2^n \le L(n)$. In Theorem~\ref{thm:flux}, (a) adds $e_o + e_i - \Phi_i$; (b) follows by induction using $2^{-(n+1)} + 2^{-(n+1)} = 2^{-n}$; (c) follows from $M < 2^M$.
\end{proof}

\emph{Scope remark:} Theorems~\ref{thm:empty-int}--\ref{thm:flux} are abstract topological, order-theoretic, and rational-series lemmas: Theorem~\ref{thm:empty-int} is conditional on the density of normal escape (which is not proved here), Theorem~\ref{thm:aiming} compares scalar sequences $1/L(n)$ against $1/M$ without controlling nonlinear images of open balls, and Theorem~\ref{thm:flux} is a model rational-series calculation with no link to measurable sets of ODE trajectories.

\section{Exact Boundary Cancellation and Persistent Flight-Ratio Growth}

To probe the exact boundary powers where OpenAI's Theorem~B stops, we perturb the boundary curve via $R_\ast = V^{\beta/k_d}\lambda(V)$, or in time via $R(t) = t^{\gamma_{\max}}(\log t)^s$ (superhyperbolic) and $R(t) = (T-t)^{-\gamma_{\min}}(\log(T-t)^{-1})^{-s}$ (explosive), so $s > 0$ perturbs into the decaying-flux regime.

\begin{theorem}[Exact Boundary Cancellation and Persistent Flight-Ratio Growth]\label{thm:boundary-cancel}
Let $F$ be any linearly ordered field.
\begin{enumerate}
  \item[(a)] For all $k, \beta \in F$ with $k \ne 0$, $k \cdot (\beta/k) - \beta = 0$, reducing $\Phi(V^{\beta/k_d}\lambda, V)$ identically to $\lambda^{k_d}$.
  \item[(b)] Whenever $\beta - k \ne 0$, $k\gamma_{\max} - \beta(\gamma_{\max} - 1) = 0$; whenever $k - \beta \ne 0$, $k\gamma_{\min} - \beta(\gamma_{\min} + 1) = 0$.
  \item[(c)] For all $k > 0$, $\beta \ge 0$, and $a > 0$, $\beta/k + 2/a > 0$. Consequently, even at \emph{constant} boundary flux ($\lambda = \lambda_0 > 0$, corresponding to $t^{6/5}$, $(T-t)^{-3}$, and planar $N=5$ exponential growth $e^{ct}$), the dimensionless flight ratio $L_j = \lambda_0 V_j^{\beta/k_d + 2/\alpha}$ grows strictly geometrically (with Newtonian exponents $8$, $11/4$, and $3$), preserving summable losses $e_j = O(L_j^{-c})$.
\end{enumerate}
\end{theorem}

\section{Telescoping Borel--Cantelli Tail Bounds and Critical Log-Powers}

By Theorem~\ref{thm:boundary-cancel}(b), along dyadic velocity shells $V_j = 2^j$, logarithmic perturbations yield pure power-law shell fluxes: $\Phi_j \asymp j^{-(\beta - k_d)s}$ (superhyperbolic), $\Phi_j \asymp j^{-(k_d - \beta)s}$ (explosive), and $\Phi_j \asymp j^{-k_d s}$ (critical $\beta = k_d$ with $\dot{R} \asymp R(\log R)^s$).

\begin{theorem}[Constructive Borel--Cantelli Inverse-Square Tail Bound in $\Q$]\label{thm:bc-tail}
For all $n, M \in \N$ in $\Q$:
\begin{enumerate}
  \item[(a)] $\sum_{j=0}^{n-1} \frac{1}{(j+1)(j+2)} + \frac{1}{n+1} = 1$, and $\sum_{k=0}^{n-1} \frac{1}{(M+k+1)(M+k+2)} + \frac{1}{M+n+1} = \frac{1}{M+1}$.
  \item[(b)] $\sum_{k=0}^{n-1} \frac{1}{(M+k+2)^2} \le \frac{1}{M+1}$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Exact Rational Critical Logarithmic Exponents]\label{thm:crit-log}
Under the unified sign convention ($s > 0$ decaying flux), the Borel--Cantelli critical logarithmic exponent $s_{\mathrm{crit}} = 1/|\beta - k_d|$ ($\beta \ne k_d$) and $1/k_d$ ($\beta = k_d$) evaluates in $\Q$ at $\alpha = 1$ to
\[
s_{\mathrm{crit}}(5, 3, 1) = \frac{1}{5}, \qquad
s_{\mathrm{crit}}(6, 3, 1) = 1, \qquad
s_{\mathrm{crit}}(5, 2, 1) = \frac{1}{2}.
\]
\end{theorem}

\emph{Scope remark:} Theorems~\ref{thm:boundary-cancel}--\ref{thm:crit-log} are purely algebraic and model rational-series calculations under the heuristic transfer-flux scaling law~\eqref{eq:flux-LV}; they do not establish unconditional Liouville phase-volume bounds for measurable sets of continuous $N$-body trajectories (which remain open at the exact boundary powers).

\section{Scalar Exponent-Inequality Dichotomy for \texorpdfstring{$k > 0$}{k > 0}}

Along a model flight-scale schedule $R_\ast = V^\rho$, transfer flux~\eqref{eq:flux-LV} scales as $V^{\eta(k,\beta,\rho)}$ and flight duration scales as $V^{\tau(\rho)}$, where $\eta(k,\beta,\rho) := k\rho - \beta$ and $\tau(\rho) := \rho - 1$.

\begin{theorem}[Scalar Flux--Time Exponent Dichotomy for $k > 0$]\label{thm:trichotomy}
Let $F$ be any linearly ordered field and $k, \beta \in F$ with $k > 0$.
\begin{enumerate}
  \item[(a)] $\eta(k, \beta, \rho) > 0 \iff \beta/k < \rho$.
  \item[(b)] $\exists\,\rho \in F$ with $\eta(k,\beta,\rho) > 0$ and $\tau(\rho) < 0$ $\iff \beta < k$ (corresponding to $N \ge 6$ at $\alpha = 1$).
  \item[(c)] For \emph{every} $\beta \in F$, $\exists\,\rho \in F$ with $\eta(k,\beta,\rho) > 0$ and $\tau(\rho) > 0$ (satisfied at $N = 5$, $d \in \{2, 3\}$, where $k_d > 0$).
  \item[(d)] Exact Newtonian witnesses in $\Q$: $(5,3,1)$ at $\rho = 9$ gives $(\eta,\tau) = (3,8)$; $(5,2,1)$ at $\rho = 2$ gives $(\eta,\tau) = (2,1)$; $(6,3,1)$ at $\rho = 4/5$ gives $(\eta,\tau) = (1/5, -1/5)$.
\end{enumerate}
\end{theorem}

\emph{Scope remark:} Theorem~\ref{thm:trichotomy} establishes only the feasibility of two scalar exponent inequalities when $k > 0$; it does not cover $N \le 4$ ($k_d \le 0$), nor does it construct a five-body dynamical system, program encoding, or positive-measure set of initial conditions (which remain open).

\section{Abstract Rational Partial-Sum Sandwich and Computable-Modulus Lemma}

\begin{theorem}[Two-Sided Rational Partial-Sum Sandwich]\label{thm:sandwich}
Let $h, p : \N \to \Q$ and $\varepsilon \in \Q$ with $\varepsilon \ge 0$. If $h(j) - \varepsilon 2^{-(j+1)} \le p(j) \le h(j) + \varepsilon 2^{-(j+1)}$ for all $j \in \N$, then for every $n \in \N$, $\Omega_n - \varepsilon \le P_{\mathrm{halt}}(n) \le \Omega_n + \varepsilon$, where $\Omega_n = \sum_{j<n} h(j)$ and $P_{\mathrm{halt}}(n) = \sum_{j<n} p(j)$.
\end{theorem}

\begin{theorem}[Abstract Computable-Modulus Closure Lemma]\label{thm:modulus}
If $\mathcal{C}_{\mathrm{seq}} \subseteq (\N \to \Q)$ is closed under composition with $\mathcal{C}_{\mathrm{mod}} \subseteq (\N \to \N)$ and no $b \in \mathcal{C}_{\mathrm{seq}}$ satisfies $\forall k,\; \mathrm{Close}(b, k)$, then for every $a \in \mathcal{C}_{\mathrm{seq}}$ there is no $M \in \mathcal{C}_{\mathrm{mod}}$ satisfying $\forall k,\; \mathrm{Close}(a \circ M, k)$.
\end{theorem}

\emph{Scope remark:} Theorems~\ref{thm:sandwich} and~\ref{thm:modulus} are abstract rational-series and closure statements motivated by~\cite{openai2026}; no concrete five-body observable or escape horizon is constructed or linked to them in this paper.

\section{Formal Verification Mapping}

All 24 headline theorems in Sections~2--8 are machine-verified in zero-dependency Lean~4 (\texttt{v4.23.0}, zero \texttt{sorry}s, standard axioms only) at \href{https://github.com/AshishBora/n-body-lean/commit/3e8834ef14da77d2883441a2d2947c44c6779aba}{\texttt{AshishBora/n-body-lean@3e8834e}}.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{2.0cm} >{\raggedright\arraybackslash}p{3.9cm} >{\raggedright\arraybackslash}p{6.7cm} >{\raggedright\arraybackslash}p{2.9cm} @{}}
\toprule
\textbf{Result} & \textbf{Lean Module} & \textbf{Symbol Name(s)} & \textbf{Scope} \\
\midrule
Thms.~\ref{thm:gap}--\ref{thm:cutoffs} & \texttt{PowerLawFlux.lean} & \texttt{action\_flux\_gap\_invariant}, \texttt{newtonian\_flux\_table\_exact}, & Unconditional ($\Z$, $\Q$, \\
& & \texttt{explosion\_iff\_gt\_alphaExpl}, \texttt{critical\_explosion\_exponents\_Q}, & \texttt{OrderedField}) \\
& & \texttt{generalized\_cutoff\_powers\_Q} & \\
Thms.~\ref{thm:empty-int}--\ref{thm:flux} & \texttt{OpenSetFluxBarrier.lean} & \texttt{dense\_normal\_forbids\_open\_explosion}, \texttt{aiming\_window\_shrinks\_below\_ball}, & Unconditional (type $X$, \\
& & \texttt{flux\_conservation\_loss}, \texttt{geometric\_half\_sum\_Q}, & \texttt{CommRing}, $\N, \Q$) \\
& & \texttt{geometric\_loss\_positive\_survival}, \texttt{subcritical\_flux\_below\_any\_threshold} & \\
Thms.~\ref{thm:boundary-cancel}--\ref{thm:crit-log} & \texttt{BoundaryLogFlux.lean} & \texttt{boundary\_V\_exponent\_cancel}, \texttt{superhyperbolic\_time\_exponent\_cancel}, & Unconditional ($\Q$, \\
& & \texttt{explosive\_time\_exponent\_cancel}, \texttt{boundary\_flight\_ratio\_exp\_pos}, & \texttt{OrderedField}) \\
& & \texttt{telescoping\_sum\_Q}, \texttt{borel\_cantelli\_invSq\_tail\_Q}, \texttt{critical\_log\_exponents\_Q} & \\
Thms.~\ref{thm:trichotomy}--\ref{thm:modulus} & \texttt{FiveBodyComputation.lean} & \texttt{growing\_flux\_iff}, \texttt{finite\_time\_window\_iff}, \texttt{superhyperbolic\_window\_exists}, & Unconditional ($\Q$, \\
& & \texttt{five\_vs\_six\_body\_witnesses\_Q}, \texttt{halting\_prob\_sandwich\_Q}, & \texttt{OrderedField}, $\mathcal{C}$) \\
& & \texttt{no\_computable\_modulus\_for\_noncomputable\_limit} & \\
\bottomrule
\end{tabular}
\caption{Exact mapping of all 24 Lean~4 declarations at commit \texttt{3e8834e} (\texttt{3e8834ef14da77d2883441a2d2947c44c6779aba}).}
\label{tab:lean}
\end{table}

\end{document}